\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage[margin=27mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,array,needspace}
\usepackage{xcolor,tikz}
\usetikzlibrary{calc,arrows.meta}
\usepackage[hidelinks]{hyperref}
\usepackage{aimr-frontmatter}
\newcommand{\PaperAssuranceStatus}[1]{%
  \par\noindent\textbf{Assurance status.} #1\par\medskip}
\hypersetup{pdftitle={The sharp local centering gap for symmetric decagons},pdfauthor={Robert Barritz}}
\ifdefined\pdfgentounicode\input{glyphtounicode}\pdfgentounicode=1\fi
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\theoremstyle{remark}
\numberwithin{equation}{section}
\PaperTitle{The sharp local centering gap for symmetric decagons}
\PaperAuthors{Robert Barritz}
\PaperPublicVersion{1}
\PaperEditionDate{6 November 2026}
\begin{document}
\PaperTitleBlock
\begin{abstract}
For an origin-symmetric planar convex body $K$, let $V(K)$ be its vertex
index and let $W(K)$ restrict the enclosing polygons to genuine
origin-centered quadrilaterals. We determine the sharp local coefficient
of their difference among polygons with at most ten vertices near the
affine-regular hexagon $H$:
\[
\lim_{r\downarrow0}\sup_{\substack{K=-K,\ \#\operatorname{vert}K\le10\\
0<d_{\mathrm{BM}}(K,H)-1\le r}}
\frac{W(K)-V(K)}{(d_{\mathrm{BM}}(K,H)-1)^2}=\frac14.
\]
The argument is conditional on the stated hexagon premises and identified
local results from earlier papers. A limit of labelled opposite vertex
pairs gives an additional metric constraint. When a corner has only one
limiting vertex pair, a full-body containment repair forces second-order
locking of the active boundary point. Together these yield the upper bound,
including multiscale approaches. Genuine decagons attain the coefficient
as an iterated limit. Combined with the earlier all-body sharpness result,
this proves that twelve is the minimum number of polygon vertices needed
to approach the all-body coefficient. No exact unrestricted minimum or
effective neighborhood is asserted.
\end{abstract}
\PaperAssuranceStatus{The results are provisional candidate theorems,
conditional on explicitly stated earlier results. Written arguments,
adversarial AI component and manuscript reviews, an AI exposition assessment
and selected calculations support them. The computations do not verify
the continuous proof or the imported premises. Further qualified human or
appropriate mechanical examination of the load-bearing arguments is needed
before treating the results as established. No qualified human mathematical
examination or formal proof verification is documented.}
\section{Introduction}

For an origin-symmetric convex body, the least total gauge of an
enclosing polygon can be smaller than the least total gauge of an
origin-centered quadrilateral. The difference is its \emph{centering
gap}. A local quadratic bound was obtained in~\cite{AllBody}.
Near the affine-regular hexagon, the sharp local quadratic
coefficient over all planar convex bodies is conditionally
$(4+3\sqrt2)/32$, and genuine twelve-gons approach that value
\cite[Theorem~2.1 and Sections~7--9]{Sharp}. We determine what happens
when the body has at most ten vertices: the coefficient falls to
$1/4$. Thus twelve is the smallest polygonal vertex count that can
approach the all-body coefficient.

Both results use two explicit conditional inputs about the hexagon:
its corrected vertex index and its complete family of minimizing
quadrilaterals~\cite{Hexagon,Equality}. We state these inputs below.
The new upper bound uses the local contact estimates of~\cite{Sharp};
it does not use that paper's all-body sharp coefficient. The all-body
sharpness sequence is used separately for the minimum-vertex corollary.

Bezdek--Litvak assert equality $6$ for affine-regular hexagons in the
printed abstract of their arXiv v1 PDF and in Remark~2 after
Theorem~4.1~\cite{BL}. Premise (H1)
uses the corrected value obtained in the candidate proof
of~\cite{Hexagon}. The conflict is therefore explicit; the complete
earlier proof is not re-audited here.

The main difficulty is making a vertex-count restriction survive
degeneration. A support contact need not be a body vertex, and distinct
vertices can approach one corner at unrelated rates. We label actual
vertices and pass to their limiting positions. Five opposite pairs
leave three possibilities. Two give bounds strictly smaller than
$1/4$. In the remaining case there is a unique vertex approaching a
particular hexagon corner.

The crux is that this unique corner vertex pins the averaged radial
point of an almost optimal centered enclosure to second order. Moving
the radial vertex toward the body vertex decreases the actual gauge
cost to first order. The two new contact lines alone need not enclose
the body. However, exact old feasibility and quantitative exposure
bound every containment miss by the product of the deformation size
and the radial displacement. One outward star displacement repairs all
body points at that smaller cost. The resulting metric inequality
adds a second cap to the all-body comparison, and the two caps give
the coefficient $1/4$.

For sharpness, an endpoint specialization of the twelve-gon moves
its auxiliary vertex into the interior of an existing edge. This
produces a genuine decagon while retaining the intrinsic sandwich.
We identify the actual global centered minimum, then compare it with
a feasible offcenter enclosure. The two separately optimized scalar
costs have a common first-order term, whose radial correction cancels.

The intended reader is familiar with gauges, polar and support
functions, compactness, planar determinants, and finite-dimensional
convex duality. The non-routine containment and vertex-limit bridges
are proved here. The exact local facts imported from the preceding
paper are collected with their source locations in
Section~\ref{upper-sec:interface}.

\section{Definitions, conditional premises, and the result}
\label{upper-sec:statement}

A convex body is compact, convex, and has nonempty interior.
Throughout $K=-K$. Its gauge and polar are
\[
 N_K(x)=\inf\{t>0:x\in tK\},\qquad
 K^\circ=\{n:n\cdot k\le1\text{ for every }k\in K\}.
\]
Thus $N_K(x)=\max_{n\in K^\circ}n\cdot x$.
For a convex polygon $P$ containing $K$, set
\[
 c_K(P)=\sum_{p\in\operatorname{vert}P}N_K(p),\qquad
 V(K)=\inf_{P\supset K}c_K(P).
\]
The sum counts distinct actual extreme vertices. Define
\[
 W(K)=\inf_{\substack{P\supset K,\ P=-P\\
                         P\text{ has four vertices}}}c_K(P).
\]
These centered polygons are genuine quadrilaterals
$\operatorname{conv}\{\pm p,\pm q\}$ with independent generators.
Both costs are invariant under invertible linear maps, and $V\le W$.

Write
\begin{equation}\label{upper-eq:constants}
 \rho=\sqrt2,\quad T=1+\rho,\quad B=T/2,\quad
 \tau=\rho-1,\quad s_0=2-\rho,\quad C_*=3+2\rho.
\end{equation}
The reference body and its gauge are
\[
 H=\operatorname{conv}\{\pm e_1,\pm e_2,\pm(1,1)\},\qquad
 N_H(x,y)=\max\{|x|,|y|,|x-y|\}.
\]
Use untranslated linear Banach--Mazur distance:
\begin{equation}\label{upper-eq:distance}
 \delta(K)=\inf\{\lambda-1:\lambda\ge1,\
 H\subset AK\subset\lambda H,\
 A\in\operatorname{GL}_2(\mathbb R)\}.
\end{equation}
No translations enter this definition.

The project-specific conditional premises are the following.
\begin{description}
\item[\textup{(H1)}] $V(H)=W(H)=C_*$, and every genuine pentagon
enclosing $H$ costs at least $6$~\cite[Theorem~1.1 and Section~5]{Hexagon}.
\item[\textup{(H2)}] Up to cyclic labels and a linear symmetry of $H$,
every minimizing enclosing quadrilateral of $H$ is
\begin{equation}\label{upper-eq:equality}
 \begin{gathered}
 \overline P(Q,S)=\left(
 \left(\frac{T}{T-1},\frac S{T-1}\right),(0,Q),
 \left(-\frac{T}{T-1},-\frac Q{T-1}\right),(0,-S)\right),\\
 Q,S\ge1,\qquad Q+S=T.
 \end{gathered}
\end{equation}
The three images under $R^j$, $j=0,1,2$, suffice, where
$R(x,y)=(x-y,x)$~\cite[Lemma~3.1]{Equality}.
\end{description}
Their complete predecessor proofs are not re-certified in this paper.
The local results of~\cite{Sharp} invoked below are used with exactly
these premises and their stated hypotheses.

Let $\mathcal P_{10}$ denote the origin-symmetric planar polygons
with at most ten actual extreme vertices. Put
\begin{equation}\label{upper-eq:C10}
 C_{10}=\lim_{r\downarrow0}
 \sup_{\substack{K\in\mathcal P_{10}\\0<\delta(K)\le r}}
 \frac{W(K)-V(K)}{\delta(K)^2}.
\end{equation}
The limit is the decreasing-neighborhood limit of the suprema.

\begin{theorem}\label{thm:main}
Assume \textup{(H1)} and \textup{(H2)}. Then
\[
 C_{10}=\frac14.
\]
In particular, for every $\varepsilon>0$ there is $r_\varepsilon>0$
such that
\[
 W(K)-V(K)\le(1/4+\varepsilon)\delta(K)^2
 \qquad(K\in\mathcal P_{10},\ 0<\delta(K)\le r_\varepsilon).
\]
Genuine origin-symmetric decagons supply a sequence whose quotient
in~\eqref{upper-eq:C10} tends to $1/4$.
\end{theorem}

The upper half is Proposition~\ref{upper-prop:bound}; the matching
lower half is Proposition~\ref{lower-prop:bound}. The lower construction
first fixes a positive auxiliary parameter, then lets the deformation
tend to zero, and finally lets the auxiliary parameter tend to zero.
Its diagonal sequence converges to $1/4$ by combining the lower
liminf with Proposition~\ref{upper-prop:bound} for the limsup.
The theorem supplies neither an effective radius nor an exact
finite-neighborhood inequality with coefficient $1/4$ and zero
remainder.

\begin{corollary}\label{cor:minvertices}
Under \textup{(H1)--(H2)}, twelve is the smallest integer $N$ for
which there is a sequence of origin-symmetric polygons with at most
$N$ vertices, $0<\delta(K)\to0$, and
\[
 \frac{W(K)-V(K)}{\delta(K)^2}
 \longrightarrow\frac{4+3\sqrt2}{32}.
\]
\end{corollary}
This corollary additionally uses the conditional twelve-gon sharpness
sequence of~\cite[Theorem~2.1 and Sections~7--9]{Sharp}. It concerns
polygonal vertex count and makes no assertion that general extremizing
convex bodies must themselves be twelve-gons.

\section{The local contact information used from the sharp bound}
\label{upper-sec:interface}

Consider an arbitrary sequence with $0<\delta(K)\to0$. Choose
sandwich parameters $h/\delta(K)\to1$. The notation $h\to0$ below
indexes this sequence; no differentiable path of bodies or minima is
assumed. The following is the exact local information used from the
preceding paper.
In a line intersection, $(x,a)$ denotes the full line through $x$
and $a$.

\begin{lemma}[Local source interface]\label{upper-lem:interface}
Assume \textup{(H1)--(H2)}. After passing to a subsequence and making
invertible linear changes of coordinates, retaining the name $K$,
the following assertions hold. The changes preserve $V,W,\delta$
and actual body-vertex count.
\begin{enumerate}
\item There is an actual minimum $P=(p,q,r,s)$ for $V(K)$, with
counterclockwise labels, which is a genuine quadrilateral. The exact sandwich is
\begin{equation}\label{upper-eq:sandwich}
 H\subset A_hK\subset(1+h)H,\qquad
 A_h=I+hX_h,\qquad
 X_h=\begin{pmatrix}\alpha&\beta\\\gamma&\omega\end{pmatrix},
\end{equation}
where $X_h$ is bounded. The points
\[
 a_0=-e_1,\qquad d_0=e_2
\]
are actual points of $K$. They need not be body vertices.

\item With $c_0=(1,1)$, the actual radial gauges and boundary points
can be written
\begin{equation}\label{upper-eq:radial}
 \begin{gathered}
 Q=N_K(q)\ge1,\quad S=N_K(s)\ge1,\quad z=Q+S,\quad b=z/2,\\
 q=-Qx,\quad s=Sy,\quad x,y\in\partial K,\qquad
 \bar v=\frac{Qx+Sy}{z}=(1-a_1h,1-a_2h)\in K,\\
 u=a_2-a_1,\qquad q_c=(q-s)/2=-b\bar v.
 \end{gathered}
\end{equation}
The offsets are bounded, $x,y=c_0+O(h)$, and
$z-T=O(\sqrt h)$. The half-sum $b=z/2$ is retained as an actual
sequence variable.

\item The centered hull
$P_c=\operatorname{conv}\{\pm p_c,\pm q_c\}$ is a genuine
enclosure of the whole body, with counterclockwise order
$(p_c,q_c,-p_c,-q_c)$ and
\[
 p_c=(q_c,a_0)\cap(-q_c,d_0).
\]
There is an actual polar form
\begin{equation}\label{upper-eq:polar}
 n=\bar n+h(E,-F)\in K^\circ,\qquad
 \bar n=(-1,1),\qquad E,F\ge0,
\end{equation}
such that $n\cdot p_c=N_K(p_c)$. All coefficients are bounded.
The selected star representatives $p,-r,p_c$ have H-radial
projections in a fixed compact interior portion of the H-edge
from $a_0$ to $d_0$.

\item Let
\[
 p_a=(q,a_0)\cap(s,d_0),\qquad
 p_b=(-s,a_0)\cap(-q,d_0),\qquad \sigma=E-F.
\]
Then $\epsilon_p=N_K(p)-n\cdot p_a$, $\epsilon_r=N_K(r)-n\cdot p_b$
and $\mathcal R=z-2N_K(q_c)$ are nonnegative, and
\begin{align}
 c_K(P_c)-V(K)&=\mathcal D-\epsilon_p-\epsilon_r-\mathcal R,
 \label{upper-eq:exact-loss}\\
 \mathcal D&=2n\cdot p_c-n\cdot p_a-n\cdot p_b\nonumber\\
 &=h^2\frac{(Q-S)^2zu[\sigma(z-1)-zu]}{2(z-1)^3}+O(h^3).
 \label{upper-eq:D}
\end{align}
The remainder is uniform over the localized family, including
different $x,y$ and vanishing $Q-S$.

\item Put $M=\max(Q,S)$, $t_h=M/z$, $D_X=\alpha-\gamma$ and
$J=\omega-\beta$. Then
\begin{align}
 D_X&\ge-\frac1{M-1}-O(h),\label{upper-eq:short-row}\\
 F+\sigma t_h+t_hD_X+(1-t_h)J&\le1+O(h),
 \label{upper-eq:outer-row}\\
 J+F&\ge-O(h).\label{upper-eq:inner-row}
\end{align}
There is an actual enclosing side of $P$ or $-P$, with normalized
outward form $\ell_K$, such that
\begin{equation}\label{upper-eq:side}
 K\subset\{\ell_K\le1\},\qquad
 \ell_K=(-1+O(h^2),\theta+O(h)),\qquad
 \theta=1-1/M,
\end{equation}
and $\ell_K(a_0)=1-O(h^2)$. There is also an actual body point $k$
with
\begin{equation}\label{upper-eq:boundary-point}
 k=(-t_h,1-t_h)+O(h),\qquad n\cdot k=1-O(h^2).
\end{equation}
Neither this point nor the contact $a_0$ is asserted to be a vertex.
\end{enumerate}
\end{lemma}

\begin{proof}[Source locations and hypotheses]
The actual minimum, its complete localization and the radial estimates
are~\cite[Section~3]{Sharp}; they use both (H1) and (H2). The full-body
centered-star certificate is~\cite[Lemma~4.1]{Sharp}. Its convex program
is strictly feasible and attained; the two anchored contacts arise
from its dual certificate. Thus its feasibility is stronger than the
two line incidences alone. The fixed symmetry $R^2$ precedes the
near-identity anchor map in~\cite[Section~5]{Sharp}.

The exact loss identity follows from the certificate, using
$n\cdot p_c=N_K(p_c)$; the uniform expansion is
\cite[Lemma~5.1]{Sharp}. The retained excess information is
\cite[Corollary~5.2]{Sharp}. Equations~\eqref{upper-eq:short-row}--
\eqref{upper-eq:inner-row}, the actual side in~\eqref{upper-eq:side},
and the actual point in~\eqref{upper-eq:boundary-point} are used from
\emph{the proof of}~\cite[Lemma~6.1]{Sharp}. The last two facts are
not part of that lemma's short displayed conclusion; its proof gives
their second-order residuals and explains the possible use of $-P$.
Here $M\ge z/2\to B>1$, as required for all the denominators and
the interior normal-cone bounds. These are local facts proved there
under (H1)--(H2), not an invocation of its all-body sharp conclusion.
\end{proof}

Two consequences will be used repeatedly. Since $V\le W\le c_K(P_c)$
and all three losses in~\eqref{upper-eq:exact-loss} are nonnegative,
\begin{equation}\label{upper-eq:near-W}
 0\le c_K(P_c)-W(K)\le Ch^2,\qquad
 0\le\mathcal R\le Ch^2,\qquad N_K(\bar v)=1-O(h^2).
\end{equation}
Also~\eqref{upper-eq:sandwich} gives $K=H+O(h)$ in Hausdorff
distance, so every coordinate and every fixed H-strip value is
bounded by its H maximum plus $O(h)$.

The reflection
\begin{equation}\label{upper-eq:reflection}
 (x,y)\longmapsto(-y,-x)
\end{equation}
preserves $H$, exchanges $a_0,d_0$, and takes $c_0$ to $-c_0$.
With cyclic relabeling it changes $(u,\sigma)$ to $(-u,-\sigma)$;
the source interface applies in the reflected chart as well
\cite[proof of Proposition~6.2]{Sharp}. We henceforth arrange $u\ge0$.

\section{Limiting vertices and the two smaller cases}
\label{upper-sec:vertices}

Fix a sequence $K\in\mathcal P_{10}$ with $0<\delta(K)\to0$ and
the chart above. Pass to a subsequence on which the number of opposite
vertex pairs is constant, at most five, and label all actual vertices.
Their limits lie in $H$ and their limiting hull is $H$. Every H-corner
therefore occurs as a vertex limit. A \emph{unique corner} below means
that exactly one labelled vertex tends to it. Its negative is unique
at the opposite corner. A second vertex approaching the same corner
at any rate occupies a second slot.

Let $\mathcal E$ be the open H-edge from $a_0$ to $d_0$. The
following cases are exhaustive:
\begin{enumerate}
\item the corner $a_0$ is unique;
\item at least two vertices tend to $a_0$, and none tends to $\mathcal E$;
\item at least two tend to $a_0$, and at least one tends to $\mathcal E$.
\end{enumerate}
In the last case the corner $c_0$ must be unique. Indeed, two pairs
at $\pm a_0$, one each at $\pm d_0,\pm c_0$, and one at
$\mathcal E\cup(-\mathcal E)$ already use five opposite pairs.
This counts actual vertex limits, not support contacts.

Pass further so all bounded coefficients converge. In limiting
formulas write
\begin{equation}\label{upper-eq:limit-scalar}
 M\in[B,\rho],\qquad t=M/T,\qquad
 \lambda=\frac{2M-T}{\tau}\in[0,1],\qquad v_*=\lambda u\ge0.
\end{equation}
Quantities in estimates retaining $O(h)$ still denote the actual
sequence variables; no rate of coefficient convergence is assumed.
Algebra in~\eqref{upper-eq:D}, with $z\to T$, gives
\begin{equation}\label{upper-eq:coefficient}
 \limsup\frac{W(K)-V(K)}{h^2}
 \le \frac{v_*[s_0\lambda\sigma-v_*]}{4\rho}.
\end{equation}
If $\lambda=0$ the right side is zero. The useful source
factorizations are
\begin{equation}\label{upper-eq:factorizations}
 \frac1{s_0}-\frac\lambda t
 =\frac{(\rho-M)T^3}{\rho M}\ge0,\qquad
 T-\frac\lambda{M-1}
 =\frac{(\rho-M)T}{M-1}\ge0.
\end{equation}

\begin{lemma}[A unique short-side corner]\label{upper-lem:unique-a}
If $a_0$ is unique, the right side of~\eqref{upper-eq:coefficient}
is at most $1/(16\rho)$.
\end{lemma}
\begin{proof}
Let $c_a$ be the unique vertex tending to $a_0$. The limiting form
of $\ell_K$ in~\eqref{upper-eq:side} strictly exposes $a_0$ on
$H$: $0<\theta<1$ uniformly. Every other labelled vertex has a
fixed positive limiting gap. In a convex representation of $a_0$,
the sum $w_h$ of its weights outside $c_a$ consequently satisfies
\[
 \varepsilon w_h\le1-\ell_K(a_0)\le Ch^2.
\]
All vertices are bounded, so
\begin{equation}\label{upper-eq:unique-a-rate}
 c_a=a_0+O(h^2).
\end{equation}
The inner point $w_a=A_h^{-1}a_0=a_0+h(\alpha,\gamma)+O(h^2)$
belongs to $K$. The same deficit argument now bounds its total weight
outside $c_a$ by $O(h)$, because $\ell_K(w_a)=1+O(h)$.
Every body vertex has $\bar n\cdot v\le1+Ch$, whereas
$\bar n\cdot c_a=1+O(h^2)$. Its positive increment under those
$O(h)$ weights is therefore at most $Ch^2$. Thus
\[
 \bar n\cdot w_a\le\bar n\cdot c_a+Ch^2,
 \qquad \gamma-\alpha\le O(h).
\]
In the limit $D_X\ge0$ and $J+F\ge0$. In particular,
$(1-t)J\ge-(1-t)F$, so~\eqref{upper-eq:outer-row} gives
\[
 t\sigma\le1-tD_X-F-(1-t)J\le1-tD_X-tF.
\]
Thus $\sigma\le1/t-D_X-F\le1/t$.
By~\eqref{upper-eq:factorizations},
$\lambda\sigma\le1/s_0$. Completing a square in
\eqref{upper-eq:coefficient} gives $1/(16\rho)$; a negative
$\lambda\sigma$ gives a nonpositive expression directly.
\end{proof}

\begin{lemma}[No vertex on the open edge]\label{upper-lem:no-edge}
If no labelled vertex has a limit in $\mathcal E$, the right side
of~\eqref{upper-eq:coefficient} is at most $1/(4\rho)$.
\end{lemma}
\begin{proof}
Use the actual point $k$ from~\eqref{upper-eq:boundary-point}.
Since $n\in K^\circ$, every vertex has $n\cdot v\le1$.
The vertices with limits outside the closed edge $[a_0,d_0]$ have
a fixed positive deficit for $\bar n$, and hence for $n$. In a
convex representation $k=\sum_jw_jv_j$, their total weight
$w_{\rm off}$ obeys
\[
 \varepsilon w_{\rm off}
 \le\sum_jw_j(1-n\cdot v_j)=1-n\cdot k\le Ch^2.
\]
The total weights tending to $a_0,d_0$ therefore tend to $t,1-t$,
respectively; both are positive.

For every vertex $v_a\to a_0$, the exact outer strip gives
\[
 \bar n\cdot v_a\le1+h-h\bar n\cdot X_hv_a.
\]
Consequently
\begin{equation}\label{upper-eq:no-edge-rate}
 n\cdot v_a\le1+h[1-D_X-E+o(1)].
\end{equation}
Only an $o(1)$ coefficient error is asserted. In particular this
includes vertices approaching $a_0$ at scales larger than $h$.
If $D_X+E>1$ in the limit, the positive total $a_0$ weight would
force $n\cdot k\le1-ch$, contrary to
\eqref{upper-eq:boundary-point}. Hence $D_X+E\le1$, and
\[
 \sigma\le1-D_X-F\le1+\frac1{M-1}.
\]
Multiplying by $\lambda\ge0$, using $\lambda\le1$ and
\eqref{upper-eq:factorizations}, yields
\[
 \lambda\sigma\le\lambda+\frac{\lambda}{M-1}\le1+T.
\]
The square bound in
\eqref{upper-eq:coefficient} is
\[
 \frac{s_0^2(1+T)^2}{16\rho}=\frac1{4\rho},
\]
again with the negative case immediate.
\end{proof}

\section{A unique radial corner and the full-body repair}
\label{upper-sec:repair}

The remaining vertex configuration has a unique vertex tending to
$c_0$. The following lemma is the new geometric input.

\begin{lemma}[Second-order radial locking]\label{upper-lem:locking}
If $c_0$ is a unique corner, with actual vertex $c\to c_0$, then
\begin{equation}\label{upper-eq:locking}
 c-\bar v=O(h^2).
\end{equation}
The constants may depend on the fixed subsequential vertex-limit
configuration. No common separation of all possible configurations
is assumed.
\end{lemma}
\begin{proof}
Let $g=(1,1)$. Every other labelled vertex has limiting $g$-value
strictly smaller than $2$. The inner point
$A_h^{-1}c_0=c_0+O(h)$ belongs to $K$, so $g\cdot c\ge2-Ch$.
The outer coordinate bounds $c_x,c_y\le1+Ch$ give
\[
 c=c_0+O(h),\qquad c-\bar v=O(h).
\]
Moreover, for some fixed $\varepsilon>0$,
$g\cdot(c-v_j)\ge\varepsilon$ for every other vertex $v_j$.
Writing $\bar v$ as a convex combination shows
\begin{equation}\label{upper-eq:sum-distance}
 g\cdot(c-\bar v)\ge c_1|c-\bar v|,
 \qquad c_1>0.
\end{equation}
Indeed the left side bounds the total weight outside $c$, and
bounded diameter bounds the distance by the same total weight.

\emph{Constructing a feasible replacement.}
Keep the actual $b=z/2$ and put
\[
 q_0=q_c=-b\bar v,\qquad q_1=-bc,\qquad
 \Delta q=q_1-q_0,
\]
so $|\Delta q|=O(h)$. Define the relaxed intersection
\[
 p(q)=(q,a_0)\cap(-q,d_0),\qquad
 p_0=p(q_0)=p_c,\qquad p_1=p(q_1).
\]
The contact determinants stay away from zero; $p(q)$ is smooth with
bounded derivatives. For the same actual $b$,
\begin{equation}\label{upper-eq:baseline-system}
 \begin{gathered}
 \begin{pmatrix}q_y&-q_x-1\\-q_y-1&q_x\end{pmatrix}p(q)
 =\begin{pmatrix}-q_y\\q_x\end{pmatrix},\\
 p(-b,-b)=\left(-\frac b{2b-1},\frac b{2b-1}\right).
 \end{gathered}
\end{equation}
The baseline side normals strictly expose $a_0,d_0$ on $H$,
uniformly for $b$ near $B>1$. Feasibility of $p_1$ is not presumed.

For $k\in K$ use the signed residuals
\[
 F_1(q,p;k)=\det(q-p,k-p),\qquad
 F_2(q,p;k)=\det(p+q,k+q).
\]
The old residuals $F_{i,0}(k)=F_i(q_0,p_0;k)$ are nonnegative
for \emph{every} $k\in K$, because $P_c$ is a full-body enclosure.
The new and old residuals both vanish at the same corresponding
anchor $a_i\in\{a_0,d_0\}$. Their difference is affine in $k$,
zero at $a_i$, and has coefficients of size $O(|\Delta q|)$.
Therefore
\begin{equation}\label{upper-eq:anchored-change}
 |F_{i,1}(k)-F_{i,0}(k)|\le C|\Delta q|\,|k-a_i|.
\end{equation}

The old side normals lie in fixed compact interior portions of the
H normal cones at these anchors, by the final-normal localization
in~\cite[proof of Lemma~4.1]{Sharp}, transported by the fixed chart.
Finite-vertex exposure on $H$ and
$K=H+O(h)$ consequently give
\begin{equation}\label{upper-eq:exposure}
 F_{i,0}(k)\ge c|k-a_i|-C_0h.
\end{equation}
Choose a fixed $L_0>2C_0/c$. If $|k-a_i|\ge L_0h$,
\eqref{upper-eq:exposure} gives
\[
 F_{i,1}(k)\ge(c/2-C|\Delta q|)|k-a_i|\ge0.
\]
If $|k-a_i|<L_0h$, use \emph{old feasibility}, not just the lower
bound~\eqref{upper-eq:exposure}, in
\eqref{upper-eq:anchored-change} to obtain
\[
 F_{i,1}(k)\ge-CL_0h|\Delta q|.
\]
This near-anchor use of exact feasibility is what saves one order.

Let $d_{\rm out}=(-1,1)$. The exact derivatives in the star variable are
\begin{equation}\label{upper-eq:repair-direction}
 \begin{split}
 \partial_pF_1[d_{\rm out}]&=-q_x-q_y+k_x+k_y,\\
 \partial_pF_2[d_{\rm out}]&=-q_x-q_y-k_x-k_y.
 \end{split}
\end{equation}
At $q=q_1$ both are at least $2b-2-O(h)>c_2>0$ for all $k\in K$.
A single displacement
$p_1\mapsto\widetilde p_1=p_1+C_2h|\Delta q|d_{\rm out}$,
with fixed large $C_2$, repairs both residual families everywhere.
Opposite sides follow from symmetry. The resulting centered hull
is genuine by its nondegenerate limit, and contains all of $K$.
This construction uses actual contacts even when they lie inside
body faces.

\emph{Comparing actual gauge costs.}
All maximizing polar forms on the small star segment are
$\bar n+O(h)$, by polar exposure at the unique dual H vertex exposed
by this compact family of star rays; this is the exposure argument
in~\cite[proof of Lemma~4.1]{Sharp} in the present chart.
Choose maximizing forms $m_0,m_1$ at $p_0,p_1$. Their two support
inequalities give the useful sandwich
\[
 m_0\cdot(p_1-p_0)\le N_K(p_1)-N_K(p_0)
             \le m_1\cdot(p_1-p_0).
\]
Consequently
\begin{equation}\label{upper-eq:gauge-increment}
 N_K(p_1)-N_K(p_0)=\bar n\cdot(p_1-p_0)+O(h|\Delta q|).
\end{equation}

Differentiating~\eqref{upper-eq:baseline-system} at that
\emph{same actual} $b$ yields
\begin{equation}\label{upper-eq:star-gradient}
 \nabla_q[2\bar n\cdot p(q)]\big|_{q=(-b,-b)}
      =\frac2{(2b-1)^2}(1,1).
\end{equation}
Since $q_0=(-b,-b)+O(h)$, bounded second derivatives and
\eqref{upper-eq:gauge-increment} give, including the repair cost,
\[
 2N_K(\widetilde p_1)\le2N_K(p_c)
 -\frac{2b}{(2b-1)^2}g\cdot(c-\bar v)+Ch|c-\bar v|.
\]
The replacement radial cost is exactly $2b$, because $c$ is an
actual body vertex. Its increase is
$2b-2N_K(q_c)=\mathcal R=O(h^2)$. By
\eqref{upper-eq:sum-distance} and the feasible replacement,
\[
 W(K)\le c_K(P_c)-c_3|c-\bar v|+Ch^2
\]
after absorbing the $h$ times distance term. Equation~\eqref{upper-eq:near-W}
now proves~\eqref{upper-eq:locking}.

Throughout, $b$ stays near $B>1$, so all constants are uniform in
that actual half-sum. Replacing it by $B$ before the variation
would lose the stated error control, since only $z-T=O(\sqrt h)$
is available.
\end{proof}

\section{The additional metric cap and the upper bound}
\label{upper-sec:bound}

\begin{lemma}\label{upper-lem:extra-cap}
In the unique-$c_0$ case the limiting coefficients satisfy
\begin{equation}\label{upper-eq:extra-cap}
 \sigma\le u+1+1/t.
\end{equation}
\end{lemma}
\begin{proof}
Let $j=A_h^{-1}c_0\in K$. Its total convex weight outside the
unique vertex $c$ is $O(h)$, by the fixed sum-functional gap used
in Lemma~\ref{upper-lem:locking}. Every other vertex can exceed
$c_x$ by at most $O(h)$, since $K=H+O(h)$ and $c_x=1+O(h)$.
Thus
\[
 j_x\le c_x+Ch^2=\bar v_x+Ch^2.
\]
Expanding the actual inner point gives
$a_1\le\alpha+\beta+O(h)$. The outer $y$-strip at the actual
point $\bar v$ gives $a_2\ge\gamma+\omega-1-O(h)$. Hence
\begin{equation}\label{upper-eq:corner-row}
 u\ge-D_X+J-1-O(h).
\end{equation}
Take limits and put $Y=-D_X-F$, $Z_0=J+F\ge0$.
Equation~\eqref{upper-eq:corner-row} reads $u\ge Y+Z_0-1$,
whereas~\eqref{upper-eq:outer-row} gives
\[
 \sigma\le Y+\frac1t-\frac{1-t}{t}Z_0.
\]
Eliminating $Y$ yields
$\sigma\le u+1+1/t-Z_0/t\le u+1+1/t$.
No zero intercept is assumed: $F$ and $J+F$ were retained.
\end{proof}

\begin{proposition}\label{upper-prop:bound}
Assume \textup{(H1)--(H2)}. For every sequence
$K\in\mathcal P_{10}$ with $0<\delta(K)\to0$,
\[
 \limsup\frac{W(K)-V(K)}{\delta(K)^2}\le\frac14.
\]
\end{proposition}
\begin{proof}
Choose the source chart and subsequences as above. If $a_0$ is
unique, Lemma~\ref{upper-lem:unique-a} gives the smaller bound
$1/(16\rho)$. If no vertex tends to $\mathcal E$,
Lemma~\ref{upper-lem:no-edge} gives $1/(4\rho)$. Both are strictly
less than $1/4$. The remaining configuration has a unique $c_0$,
so Lemma~\ref{upper-lem:extra-cap} applies.

For the limiting coefficients, equations~\eqref{upper-eq:short-row}--
\eqref{upper-eq:inner-row} and $F\ge0$ give
\[
 \sigma\le\frac1t-D_X-F
       \le\frac1t+\frac1{M-1}.
\]
Multiplication by $\lambda\ge0$ and the two inequalities
in~\eqref{upper-eq:factorizations} therefore give
$\lambda\sigma\le1/s_0+T$. The new cap gives
\[
 \lambda\sigma\le v_*+\beta_*(M),\qquad
 \beta_*(M)=\lambda(1+T/M).
\]
The exact endpoint deficit
\begin{equation}\label{upper-eq:beta-deficit}
 1+\frac T\rho-\beta_*(M)
 =\frac{(\rho-M)(2M+T^2/\rho)}{\tau M}\ge0
\end{equation}
therefore bounds~\eqref{upper-eq:coefficient} by
\begin{equation}\label{upper-eq:envelope}
 \frac{v_*[\min\{T,s_0v_*+c\}-v_*]}{4\rho},
 \qquad c=s_0(1+T/\rho)=3-\rho.
\end{equation}
Here $s_0(T+1/s_0)=T$. The two branches meet at $v_*=\rho$.
For $0\le v_*\le\rho$ the numerator is
$v_*(c-\tau v_*)$; its derivative is at least
$c-2\tau\rho=\tau>0$. For $v_*\ge\rho$ the numerator is
$v_*(T-v_*)$, whose derivative is at most
$T-2\rho=-\tau<0$. Thus the maximum is
\[
 \frac{\rho(T-\rho)}{4\rho}=\frac14.
\]
This includes $\lambda=0$ without division and all signs of
$\sigma$.

Every subsequential vertex-limit configuration has now been covered.
The constants in a unique-corner gap may depend on that configuration;
this causes no uniformity gap. If no common neighborhood existed for
$1/4+\varepsilon$, choose a sequence of excessive quotients with
$0<\delta\to0$. Fix its cardinality and labels, then extract the
finite chart choice, coefficient limits and vertex limits. Its one
configuration lies in an exhausted case, with fixed positive gaps
where needed, and contradicts the bound just proved. If another vertex
also approached a corner, it would instead occupy a second slot and
enter another case.

Finally $h/\delta(K)\to1$ transfers the bound from $h$ to the
intrinsic distance. This proves the stated sequential bound and the
uniform-neighborhood upper assertion in Theorem~\ref{thm:main}.
\end{proof}

\section{A matching family of genuine decagons}
\label{sec:decagon-construction}

The lower bound requires the actual value of $W$ along a family, whereas
an upper bound on $V$ is enough. We construct two enclosing branches and
then exclude the other two limiting centered orientations. The geometric
change from the twelve-gon of~\cite[Sections~7--9]{Sharp} is simple: its
auxiliary diagonal point will lie on an existing edge. The resulting
body has ten extreme vertices, while the intrinsic sandwich survives.

Throughout this section fix $\eta>0$ sufficiently small and then let
$e\downarrow0$. All constants and small-$e$ thresholds may depend on this
fixed $\eta$. Set
\begin{equation}\label{eq:decagon-parameters}
 G_0=2+\rho,\qquad s=s_0+\eta,\qquad
 m=T+\frac1s-\eta,\qquad A_e=1-e,\qquad D_e=1-Te.
\end{equation}
The other constants retain their definitions above. For clarity, $s$ and
$m$ in this section are the scalar
parameters in~\eqref{eq:decagon-parameters}. Define
\begin{equation}\label{eq:decagon-family}
 \begin{gathered}
 v_e=(A_e,D_e),\qquad z_e=(-s,1-s+sme),\qquad
 w_e=(-1+\rho e,2Te),\\
 K_{e,\eta}=\operatorname{conv}
       \{\pm e_1,\pm v_e,\pm e_2,\pm z_e,\pm w_e\}.
 \end{gathered}
\end{equation}
At $\eta=0$ one has $s=s_0\in(0,1)$ and $m-G_0=\rho/2>0$.
Thus $0<s<1$ and $m>G_0$ for all sufficiently small fixed positive
$\eta$.

\subsection{Vertices, facets and the intrinsic sandwich}

\begin{lemma}\label{lem:decagon-geometry}
For each fixed sufficiently small $\eta>0$ and all sufficiently small
$e>0$, the body $K_{e,\eta}$ has ten genuine extreme vertices, in the
half-order $e_1,v_e,e_2,z_e,w_e,-e_1$. Its gauge is the maximum of the
absolute values of the five forms
\begin{equation}\label{eq:decagon-facets}
 \begin{gathered}
 n_0=(1,e/D_e),\qquad n_1=(Te/A_e,1),\\
 n_u=(-1+me,1),\qquad n_4=(-1,1/G_0),\\
 n_l=\frac{(-(1-s)+(2T-sm)e,\ (1-s)-\rho e)}
 {(1-s)+[s(m-G_0)-\rho]e-\rho sme^2}.
 \end{gathered}
\end{equation}
\end{lemma}
\begin{proof}
The five distinct turns, at $v_e,e_2,z_e,w_e,-e_1$, are
\begin{equation}\label{eq:decagon-turns}
 \begin{gathered}
 1-G_0e,\qquad s[1+(\rho-m)e+me^2],\qquad
 se(m-G_0-\rho me),\\
 G_0(1-s)e-\rho sme^2,\qquad \rho e(1+e).
 \end{gathered}
\end{equation}
Their first nonzero coefficients are positive. The rays have the stated
cyclic order, so all ten vertices are extreme. The forms $n_0,n_1,n_u,
 n_l,n_4$ equal one on the successive edges
$[e_1,v_e]$, $[v_e,e_2]$, $[e_2,z_e]$, $[z_e,w_e]$ and
$[w_e,-e_1]$. Here $A_e,D_e\to1$, $G_0>0$, and the denominator of
$n_l$ tends to $1-s>0$. The strict turns
therefore give their support orientation and the gauge formula.
\end{proof}

\begin{lemma}\label{lem:decagon-sandwich}
Let
\begin{equation}\label{eq:decagon-map}
 M_e=\begin{pmatrix}1+e&0\\G_0e&1\end{pmatrix}.
\end{equation}
For each fixed sufficiently small $\eta>0$ and all sufficiently small
$e>0$,
\begin{equation}\label{eq:decagon-sandwich}
 H\subset M_eK_{e,\eta}\subset(1+e+G_0e^2)H,\qquad
 0<\delta(K_{e,\eta})\le e+G_0e^2.
\end{equation}
\end{lemma}
\begin{proof}
The point that was an additional vertex in the twelve-gon construction is
now exactly
\begin{equation}\label{eq:decagon-redundant-point}
 j_e=M_e^{-1}(1,1)=\frac{(1,D_e)}{1+e}
                  =\frac{e e_1+v_e}{1+e}\in[e_1,v_e].
\end{equation}
Its segment parameter is strictly between zero and one. Thus it supplies
an inner contact without adding an extreme vertex. Also
$M_e^{-1}e_2=e_2$, and
\[
 M_e^{-1}e_1=(1-\lambda_e)e_1+\lambda_e(-w_e),\qquad
 \lambda_e=\frac1{\rho(1+e)}\in(0,1).
\]
These three incidences and central symmetry give the inner inclusion.

For the outer inclusion use
$N_H(x,y)=\max\{|x|,|y|,|x-y|\}$. At the five generators the maximal
relevant strip values after $M_e$ are
\[
\begin{array}{c|c}
 e_1&1+e\\
 v_e&1+e-G_0e^2\\
 e_2&1\\
 z_e&1+(1-s\eta)e\\
 w_e&1+e+G_0e^2.
\end{array}
\]
The remaining signed strips have fixed limiting slack or smaller first
or second coefficients. This proves the outer inclusion for small $e$.
If $\delta(K_{e,\eta})=0$, a sequence of sandwich maps and their inverses
is bounded; an invertible subsequential limit would take this fixed body
onto $H$. An invertible linear map preserves the number of extreme
vertices, contradicting Lemma~\ref{lem:decagon-geometry}.
\end{proof}

\subsection{Feasible centered and off-center branches}

For $Q,S>0$, put $Z=Q+S$ and define
\begin{equation}\label{eq:decagon-contact-family}
 \begin{split}
 p_e(Q,S)&=
 \frac{\bigl(A_eS[(A_e-D_e)Q-1],\ D_eQ[1+(A_e-D_e)S]\bigr)}
      {A_eQ+D_eS-1},\\
 P_e(Q,S)&=\bigl(p_e(Q,S),-Qv_e,-p_e(S,Q),Sv_e\bigr),\\
 F_e(Q,S)&=Z+n_u\cdot p_e(Q,S)+n_u\cdot p_e(S,Q).
 \end{split}
\end{equation}
The two branches use
\begin{equation}\label{eq:decagon-branches}
 P_{c,e}(Z)=P_e(Z/2,Z/2),\qquad
 P_{a,e}(Z)=P_e(1+\eta,Z-1-\eta).
\end{equation}
The first is origin-centered; the second need not be.

\begin{lemma}\label{lem:decagon-branches}
For each fixed sufficiently small $\eta>0$, there is a fixed closed
interval $I_\eta$ about $T$ such that both branches
in~\eqref{eq:decagon-branches} are genuine enclosures of $K_{e,\eta}$
for every $Z\in I_\eta$ and all sufficiently small $e>0$. Their actual
vertex costs equal the corresponding $F_e$ values.
\end{lemma}
\begin{proof}
At $e=0$,
\[
 p_0(Q,S)=\frac{(-S,Q)}{Z-1}.
\]
The two branches are genuine quadrilaterals near the respective
hexagon-minimum enclosures. The four anchor incidences with
$\pm e_1,\pm e_2$ are exact; for example
\[
 \det(-Qv_e-p_e,-e_1-p_e)=0,\qquad
 \det(Sv_e-p_e,e_2-p_e)=0.
\]
Here $p_e=p_e(Q,S)$, and the opposite incidences follow by negation and
interchanging $Q,S$.

We check the other body vertices by class. Both $Q,S>1$ on a sufficiently
small fixed interval about $T$, so $\pm v_e$ lie strictly inside the
radial diagonal from $-Qv_e$ to $Sv_e$ and have positive limiting side
slack. The limit of $z_e$ lies in the open hexagon edge
$(-e_1,e_2)$, whose endpoints meet different enclosure sides; it
therefore has strict limiting slack in all four tests. For $\pm w_e$
the only tests with zero limiting slack have first coefficients
\begin{equation}\label{eq:decagon-w-margins}
 \frac{Z(2T-G_0Q)}{Z-1},\qquad
 \frac{Z(2T-G_0S)}{Z-1}.
\end{equation}
One representative exact residual is
\[
 \det(-Qv_e-p_e,w_e-p_e)
 =\frac{A_e\,Z\,e\,[2T-Q(2TA_e-\rho D_e)]}
        {A_eQ+D_eS-1}.
\]
The exchanged residual gives the second coefficient. Both coefficients
in~\eqref{eq:decagon-w-margins} are positive at $Z=T$: the centered
values are $B,B$, and the other values are $1+\eta,\rho-\eta$, both
less than $\rho$. Every remaining nonincident test has a positive
constant term. A finite list, continuity, and shrinking $I_\eta$ give
containment uniformly over that interval.

For reference, the containment tests have the following classes.
The tests for negative generators follow by negation and interchanging
$Q,S$; this also covers the off-center branch.
\begin{center}\small
\begin{tabular}{@{}p{0.17\textwidth}p{0.75\textwidth}@{}}
\toprule
Generators & Residual information at fixed $\eta>0$\\
\midrule
$\pm e_1,\pm e_2$ & The displayed anchor contacts are exact identities;
the other tests have strict limiting slack.\\[3pt]
$\pm v_e$ & All side residuals have strict limiting slack because
$Q,S>1$.\\[3pt]
$\pm z_e$ & All have strict limiting slack: each limit lies in the
open edge between two different enclosure contacts.\\[3pt]
$\pm w_e$ & The two zero-limit tests have the positive first
coefficients in~\eqref{eq:decagon-w-margins}; the other tests have
strict limiting slack.\\
\bottomrule
\end{tabular}
\end{center}

For the cost, the radial gauges are exactly $Q,S$, since $v_e$ is an
actual body vertex. At a star the only coalescing gauge competitor is
$n_l$. With
\[
 \chi=\frac{s(m-G_0)}{1-s}>0,
\]
one has
\begin{equation}\label{eq:decagon-star-margin}
 \begin{split}
 n_l&=(-1+G_0e,1-\chi e)+O_\eta(e^2),\\
 (n_u-n_l)\cdot p_e(Q,S)
 &=\frac{e(m-G_0)[sQ-(1-s)S]}{(1-s)(Z-1)}+O_\eta(e^2).
 \end{split}
\end{equation}
The displayed coefficient and its exchanged counterpart are positive:
$s=s_0+\eta$ exceeds both $Q/Z$ and $S/Z$ on a smaller interval.
The other signed forms have fixed positive gaps. Indeed, at $e=0$
the selected value is $Z/(Z-1)$, the two coordinate values are bounded
by $\max(Q,S)/(Z-1)$, and the $n_4$ value is bounded by
$(S+Q/G_0)/(Z-1)$, or its exchanged version. All are strictly smaller.
Thus $n_u$ gives the gauges of $p_e(Q,S),p_e(S,Q)$, and $-n_u$ gives
the gauge of the opposite star in~\eqref{eq:decagon-contact-family}.
This proves the cost formula.
\end{proof}

The fixed positive $\eta$ avoids a false endpoint shortcut. The corner
tests require
\[
 Q,S\le\frac{2T}{G_0-\rho e}.
\]
At a nominal choice $Q=1$, an unconstrained positive radial drift of
$Z$ can violate the bound on $S$. We use only the uniformly feasible
fixed-$\eta$ branch in~\eqref{eq:decagon-branches}.

\subsection{The actual global centered minimum}
\label{subsec:decagon-global-W}

We first identify the minimum in the main neighborhood and then rule
out both other limiting orientations. This distinction matters: the
cost of a feasible centered branch alone is an upper bound on $W$.
The reset and clamp calculations below adapt the general-parameter
arguments of~\cite[Section~8]{Sharp} and
\cite[Sections~3--4]{NoLinear}; their changed forms at $A_e=1-e$ are
displayed here.

\begin{lemma}\label{lem:decagon-main-W}
The minimum among centered enclosures in the main neighborhood is
\begin{equation}\label{eq:decagon-main-W}
 \min_{Z\in I_\eta}F_e(Z/2,Z/2).
\end{equation}
\end{lemma}
\begin{proof}
The two actual forms at $v_e$ are $n_0,n_1$, with limits $(1,0),(0,1)$.
Their convex combination with equal components is
\[
 L_e=\frac{(1,1)}{A_e+D_e},\qquad L_e\cdot v_e=1.
\]
Its two weights tend to $1/2$, so both stay bounded away from zero.
For a radial vertex $q$ near $-Bv_e$, set
\[
 Q=-L_e\cdot q,\qquad \xi=(n_0-n_1)\cdot q.
\]
The two valid forms give $N_K(q)\ge Q+c|\xi|$ for a fixed $c>0$,
where $K=K_{e,\eta}$. The reset $\xi=0$ is exactly $q=-Qv_e$.

For a centered enclosure with cyclic vertices $p,q,-p,-q$, necessary
containment at $-e_1,e_2$ gives the two inward inequalities
\begin{equation}\label{eq:decagon-main-system}
 U(q)p\ge c(q),\qquad
 U(q)=\begin{pmatrix}q_y&-q_x-1\\1+q_y&-q_x\end{pmatrix},\qquad
 c(q)=\begin{pmatrix}-q_y\\-q_x\end{pmatrix}.
\end{equation}
Their rows are respectively
$\det(q-p,-e_1-p)\ge0$ and $\det(p+q,e_2+q)\ge0$.
Let $\pi_e(q)$ solve the equalities. At $e=0$, $q=(-Q,-Q)$,
the form $n_u=(-1,1)$ is the sum of the two rows divided by $2Q-1$.
Both dual weights are positive and stay so on a fixed collar.
Consequently each actual star gauge is bounded below by the selected
intersection value; negation handles the other star. Put
\[
 \Sigma_e(Q,\xi)=2n_u\cdot\pi_e(q).
\]
This is a smooth rational function on the collar.

At fixed $Q$, the limiting transverse direction is proportional to
$(1,-1)$. In that direction the derivative of $U$ has both rows
$(-1,-1)$, its solution at the reset has coordinate sum zero, and the
derivative of $c$ is $(1,-1)$. The equal dual weights therefore give
\[
 \partial_\xi\Sigma_0(Q,0)=0
\]
for every $Q$ near $B$. First choose an outer collar and a small-$e$
threshold on which $|\partial_\xi\Sigma_e|\le c$, then an inner
collar whose reset segments remain in it and for which $2Q\in I_\eta$.
Integration gives, for every
actual centered polygon in the inner collar,
\[
 2N_K(q)+2N_K(p)
 \ge 2Q+\Sigma_e(Q,0)+c|\xi|
 =F_e(Q,Q)+c|\xi|.
\]
No relaxed reset polygon is assumed feasible. The matching centered
polygons are feasible by Lemma~\ref{lem:decagon-branches}. The scalar
expansion~\eqref{eq:decagon-common-first} below, with $G''(T)>0$,
places the centered scalar minimizer at $Z=T+O_\eta(e)$, hence inside
the inner collar for sufficiently small $e$. This proves
\eqref{eq:decagon-main-W}.
\end{proof}

\begin{lemma}\label{lem:decagon-competing-W}
Every sequence of centered enclosures localizing at either other
centered $H$-minimum has cost at least
\begin{equation}\label{eq:decagon-competing-coefficients}
 C_*+\kappa_je+o_\eta(e),\qquad
 \kappa_0=BT,\qquad \kappa_1=B(\rho-3).
\end{equation}
The second coefficient is a sufficient lower coefficient; no exact
first derivative of that orientation is asserted.
\end{lemma}
\begin{proof}
Introduce the smaller splitting body
\[
 K_e^0=\operatorname{conv}\{\pm e_1,\pm v_e,\pm e_2,\pm w_e\}.
\]
Write $\gamma=\rho$, $d=2T$ and $C_e=1-\gamma e$. Thus
$0<\gamma<d$. No assertion specialized to $\gamma<1$ or
$d=\gamma+1$ is used. Its additional old form is
\[
 n_2=(-(1-de)/C_e,1).
\]

\emph{Orientation $0$: the balanced cusp.}
Near $Be_2$ use
\[
 L_e^0=\tfrac12(n_1+n_2),\qquad Q=L_e^0\cdot q,\qquad
 \xi=(n_1-n_2)\cdot q.
\]
These are the two active old radial forms, and hence
$N_{K_e^0}(q)=Q+|\xi|/2$ exactly. At $e=0$ the coordinates are
$q=(\xi,Q+\xi/2)$; for every small $e$, the reset is $q=Qe_2$.
The necessary contacts $v_e,-w_e$ give
\begin{equation}\label{eq:decagon-U0}
 \begin{gathered}
 U_e^0p\ge c_e^0,\qquad
 U_e^0=\begin{pmatrix}q_y-D_e&A_e-q_x\\q_y-de&-C_e-q_x\end{pmatrix},\\
 c_e^0=\begin{pmatrix}A_eq_y-D_eq_x\\C_eq_y+deq_x\end{pmatrix}.
 \end{gathered}
\end{equation}
The two inward residuals are
$\det(q-p,v_e-p)$ and $\det(p+q,-w_e+q)$.
At $e=\xi=0$, $n_0=(1,0)$ has both dual weights $1/(2Q-1)$.
They remain positive on a fixed collar. If $\pi_e^0$ solves the
equalities, both stars are bounded below by
$\Sigma_e^0(Q,\xi)=2n_0\cdot\pi_e^0$.

The limiting rows in~\eqref{eq:decagon-U0} are
\[
 (Q-1+\xi/2,1-\xi),\quad(Q+\xi/2,-1-\xi),
\]
with right-hand sides $Q-\xi/2,Q+\xi/2$. Differentiating their
solution gives $\partial_\xi\Sigma_0^0(Q,0)=0$ for every nearby $Q$.
Choose the outer collar and its threshold first, so
$|\partial_\xi\Sigma_e^0|\le1/2$, then the inner collar. Every actual
old centered enclosure there has cost at least
\[
 2Q+|\xi|+\Sigma_e^0(Q,\xi)
 \ge2Q+\Sigma_e^0(Q,0)+|\xi|/2.
\]
At the reset, putting $Z=2Q$, the equality solution is
\[
 (\pi_e^0)_x=
 \frac{A_eC_eZ}{A_e(Q-de)-C_e(D_e-Q)},\qquad
 (\pi_e^0)_y=Q+(D_e-Q)(\pi_e^0)_x/A_e.
\]
Its lower objective expands as
\begin{equation}\label{eq:decagon-orientation0-first}
 2Q+2n_0\cdot\pi_e^0
 =G(Z)+e\frac{Z[1-2T+2d-\gamma Z]}{(Z-1)^2}
       +O_\eta(e^2),\qquad
 G(Z)=Z+\frac{2Z}{Z-1}.
\end{equation}
At $Z=T$ the first coefficient is $B(1+\rho)=BT$.

\emph{Orientation $1$: a clamp of the full objective.}
Put $\vartheta=\gamma/d$ and write
$q=(-Q+\vartheta y,y)$. The three competing old forms are
$-n_0,n_2,n_4$, and their exact radial excess is
\begin{equation}\label{eq:decagon-radial-excess}
 N_{K_e^0}(q)-Q
 =\max\{0,-a_e^-y,a_e^+(y-dQe)\},\qquad
 a_e^-=\vartheta+e/D_e>0,\quad
 a_e^+=(1-\vartheta)/C_e>0.
\end{equation}
With $q_x=-Q+\vartheta y$, the inward contact system at $e_2,v_e$ is
\begin{equation}\label{eq:decagon-U1}
 U_e^1p\ge c_e^1,\qquad
 U_e^1=\begin{pmatrix}y-1&-q_x\\y+D_e&-A_e-q_x\end{pmatrix},\qquad
 c_e^1=\begin{pmatrix}-q_x\\A_ey-D_eq_x\end{pmatrix}.
\end{equation}
The selected form is $n_1$. Both dual weights equal $1/(2Q-1)$ at
$e=y=0$ and remain positive on a fixed collar. Negating the contacts
and the star handles the opposite star with selected form $-n_1$.
Thus the equality solution $\pi_e^1$ bounds \emph{both} stars through
$\Sigma_e^1(Q,y)=2n_1\cdot\pi_e^1$, and the full lower objective is
\[
 \mathcal J_e(Q,y)=2Q+
 2\max\{0,-a_e^-y,a_e^+(y-dQe)\}+\Sigma_e^1(Q,y).
\]
Direct differentiation of~\eqref{eq:decagon-U1} gives
\[
 \partial_y\Sigma_0^1(Q,0)=\frac{2(2\vartheta-1)}{(2Q-1)^2}.
\]
At $Q=B$, the exterior derivatives of the full objective are
$-2\vartheta+(2\vartheta-1)=-1$ on the left and
$2(1-\vartheta)+(2\vartheta-1)=1$ on the right. Choose an outer
collar about $(B,0)$ and a threshold on $e$ so that throughout it
\[
 \partial_y\Sigma_e^1-2a_e^-\le-\tfrac12,\qquad
 \partial_y\Sigma_e^1+2a_e^+\ge\tfrac12.
\]
On $y<0$ only $-a_e^-y$ is active in the maximum, and on $y>dQe$
only $a_e^+(y-dQe)$ is active. Integration yields
\begin{equation}\label{eq:decagon-clamp}
 \mathcal J_e(Q,y)\ge
 \begin{cases}
  \mathcal J_e(Q,0)+|y|/2,&y<0,\\
  \mathcal J_e(Q,dQe)+(y-dQe)/2,&y>dQe.
 \end{cases}
\end{equation}
Only afterward choose an inner collar whose segments to
$[0,dQe]$ stay in the outer one for all sufficiently small $e$.
At the endpoints continuity gives equality in the corresponding
comparison. This clips the \emph{full} objective; no a priori $O(e)$
transverse displacement is assumed, and central symmetry has already
included the opposite star.

On the plateau write $y=de\upsilon$, $0\le\upsilon\le Q$, and
$Z=2Q$. The radial excess is zero. Expanding the equality system gives
\begin{equation}\label{eq:decagon-orientation1-first}
 2Q+\Sigma_e^1
 =G(Z)+e\frac{Z(T-2)+2(2\rho-2T)\upsilon}{(Z-1)^2}
       +O_\eta(e^2).
\end{equation}
The remainder is uniform on the clamped compact interval. Since
$2\rho-2T=-2$, minimizing the first coefficient gives
$Z(\rho-3)/(Z-1)^2$, whose value at $T$ is $B(\rho-3)$.

For both orientations the first function is Lipschitz in a fixed
radial collar and the denominators stay away from zero. The identity
\[
 G(Z)-C_* =\frac{(Z-T)^2}{Z-1}
\]
absorbs the term $e[\varphi_j(Z)-\varphi_j(T)]$ by square completion.
The old lower objectives therefore have bounds
$C_*+\kappa_je-C_\eta e^2$ with the coefficients
in~\eqref{eq:decagon-competing-coefficients}, for arbitrary radial
drift toward $T$.

\emph{Transfer to the decagon gauge.}
Adding $z_e$ enlarges the old body and lowers its gauge. Its forms obey
\begin{equation}\label{eq:decagon-gauge-transfer}
 \begin{split}
 n_2-n_u&=((G_0-m)e+O_\eta(e^2),0),\\
 n_2-n_l&=(O_\eta(e^2),\chi e+O_\eta(e^2)).
 \end{split}
\end{equation}
Near the $e_2$ axis compare $n_1,n_2$ with $n_1,n_u$; the radial
loss is at most $C_\eta e|q_x|+C_\eta e^2=o(e)$ along every bounded
localizing sequence. Near the $e_1$ axis compare
$-n_0,n_2,n_4$ with $-n_0,n_l,n_4$; the loss is at most
$C_\eta e|q_y|+C_\eta e^2=o(e)$. Opposite rays follow by symmetry; no quantitative convergence rate is
used. At the stars, the selected $n_0$ and $n_1$ remain actual valid forms
of $K_{e,\eta}$. There is no orientation-$0$ star loss here:
$n_0=(1,e/D_e)$ is already its actual facet form. This is the relevant
difference from the twelve-gon's parameter greater than one.
Subtracting the two radial $o(e)$ losses proves
\eqref{eq:decagon-competing-coefficients} for the actual decagon cost.
\end{proof}

\begin{proposition}\label{prop:decagon-global-W}
Assume \textup{(H1)--(H2)}. For each fixed sufficiently small $\eta>0$ and all sufficiently small
$e>0$,
\begin{equation}\label{eq:decagon-global-W}
 W(K_{e,\eta})=\min_{Z\in I_\eta}F_e(Z/2,Z/2).
\end{equation}
\end{proposition}
\begin{proof}
Centered minima are attained: bounded cost bounds both generators,
and a limiting centered hull containing a full-dimensional body is a
genuine quadrilateral. The family converges to $H$. The feasible
centered branch tends in cost to $C_*$, while a convergent subsequence
of minimizing centered hulls gives the reverse limiting inequality.
Thus every limiting centered minimum is a minimum of $H$. By
(H1)--(H2), supplied in~\cite[Theorem~1.1 and Section~5]{Hexagon}
and~\cite[Lemma~3.1]{Equality}, it belongs to one of the three centered
orientations.

The main feasible branch at $Z=T$ has first coefficient
\[
 \kappa_2=B(1+T-\rho m).
\]
At $\eta=0$,
\[
 \kappa_2=-BT,\qquad \kappa_1-\kappa_2=1,\qquad
 \kappa_0-\kappa_2=C_*>0.
\]
Continuity preserves both strict gaps for fixed sufficiently small
positive $\eta$. A sequence of centered minimizers in either other
neighborhood would contradict Lemma~\ref{lem:decagon-competing-W}
after division by $e$. All centered minima therefore eventually lie
in the main neighborhood, where Lemma~\ref{lem:decagon-main-W} applies.
\end{proof}

\subsection{Scalar optimization and the lower coefficient}

To make the second-order comparison explicit, write $\Pi=QS$,
$r_e=A_e-D_e=\rho e$, and $\zeta_e=1-me$. The rational kernel is
\begin{equation}\label{eq:decagon-kernel}
 F_e=Z+
 \frac{Z^2(\zeta_eA_e^2+D_e^2)-Z(\zeta_eA_e+D_e)
 +(A_e+D_e)Zr_e(D_e-\zeta_eA_e)\Pi}
 {A_eD_eZ^2-(A_e+D_e)Z+1+r_e^2\Pi}.
\end{equation}
Its denominator stays separated from zero on a fixed collar. Define
\[
 \Phi_{c,e}(Z)=F_e(Z/2,Z/2),\qquad
 \Phi_{a,e}(Z)=F_e(1+\eta,Z-1-\eta).
\]
For $j\in\{c,a\}$, both have the same zeroth and first functions,
\begin{equation}\label{eq:decagon-common-first}
 \Phi_{j,e}(Z)=G(Z)+e f_1(Z)+e^2g_j(Z)+O_\eta(e^3),\qquad
 f_1(Z)=\frac{Z[G_0-m(Z-1)]}{(Z-1)^2}.
\end{equation}
Because $G'(T)=0$ and $G''(T)=\rho>0$, after shrinking $I_\eta$
both scalar functions have a unique interior minimum with displacement
$O_\eta(e)$ from $T$. Their optimized values are
\[
 C_*+e f_1(T)+e^2\left[g_j(T)-\frac{f_1'(T)^2}{2\rho}\right]
       +O_\eta(e^3).
\]
The common radial correction therefore cancels. Differentiating
\eqref{eq:decagon-kernel} gives
\[
 \partial_\Pi F_e
 =\frac{2\rho Z[m(Z-1)-\rho Z]}{(Z-1)^3}\,e^2
       +O_\eta(e^3).
\]
At $Z=T$ its coefficient is $2T(m-T)/\rho$. The product difference
between the two branches at $T$ is $(\tau-2\eta)^2/4$. Hence
\begin{equation}\label{eq:decagon-ceta}
 \min\Phi_{c,e}-\min\Phi_{a,e}
 =c_\eta e^2+O_\eta(e^3),\qquad
 c_\eta=\frac{(\tau-2\eta)^2T(m-T)}{2\rho}>0,
 \qquad \lim_{\eta\downarrow0}c_\eta=\frac14.
\end{equation}

For fixed $\eta$, $c_\eta$ is only a lower bound for the centering-gap
coefficient. The chosen off-center branch need not attain $V$; no exact
fixed-$\eta$ coefficient is asserted.

\begin{proposition}\label{prop:decagon-lower}\label{lower-prop:bound}
Under \textup{(H1)--(H2)}, the decagons in~\eqref{eq:decagon-family}
satisfy, for each fixed sufficiently small $\eta>0$,
\[
 W(K_{e,\eta})-V(K_{e,\eta})
 \ge c_\eta e^2-O_\eta(e^3),\qquad
 \liminf_{e\downarrow0}
 \frac{W(K_{e,\eta})-V(K_{e,\eta})}{\delta(K_{e,\eta})^2}
 \ge c_\eta.
\]
Consequently $C_{10}\ge1/4$.
\end{proposition}
\begin{proof}
Proposition~\ref{prop:decagon-global-W} gives the actual $W$ value.
The feasible off-center branch gives only
$V(K_{e,\eta})\le\min\Phi_{a,e}$, which is the direction needed.
Equation~\eqref{eq:decagon-ceta} proves the first inequality. Its lower
bound is positive for sufficiently small $e$. Divide it by the
\emph{upper} distance estimate
$\delta(K_{e,\eta})^2\le(e+G_0e^2)^2$ from
Lemma~\ref{lem:decagon-sandwich}, and let $e\downarrow0$ at fixed
$\eta$. Finally let $\eta\downarrow0$. Equivalently, choose a diagonal
sequence of genuine decagons with quotient liminf at least $1/4$.
Proposition~\ref{upper-prop:bound} supplies its limsup at most $1/4$,
so its quotient converges to $1/4$. This proves the lower bound on $C_{10}$.
No exact formula for $V$ or cutoff uniform in $e/\eta$ is used.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:minvertices}]
An origin-symmetric planar polygon with interior has an even number of
extreme vertices. Thus fewer than twelve means at most ten. Proposition~\ref{upper-prop:bound} and
\[
 \frac14<\frac{4+3\sqrt2}{32}
\]
exclude every such sequence from approaching the all-body coefficient.
The published twelve-gon sequence does approach that coefficient under
the same conditional inputs~\cite[Theorem~2.1 and Sections~7--9]{Sharp}.
Therefore twelve is the minimum polygonal vertex count for that purpose.
This is not a classification of all extremizing convex bodies.
\end{proof}

\section{Scope, further extensions, and assurance}\label{sec:assurance}
\paragraph{Scope and further directions.}
The coefficient concerns the untranslated linear Banach--Mazur distance
and origin-symmetric planar polygons with at most ten actual extreme
vertices. It supplies, for every positive error in the coefficient, a
common sufficiently small neighborhood; it is not an exact finite-radius
inequality with coefficient $1/4$ and zero remainder. The lower family
first fixes a positive auxiliary parameter, lets the deformation tend to
zero, and then lets the auxiliary parameter tend to zero. No effective
cutoff uniform in both parameters, exact formula for its unrestricted
minimum, or classification of all extremizing sequences is claimed.
The minimum-twelve-vertices corollary additionally imports the earlier
all-body sharp coefficient and a genuine twelve-gon sequence. Quantitative
rigidity and effective neighborhoods remain open directions.

\paragraph{Research standard, status and proof coverage.}
The author uses the AI Assisted Mathematical Research Public Release Standard
(AIM-R), the author's own published research and verification protocol,
version~2.6, editorial edition~2~\cite{Standard}, with its organization and
readability companion~\cite{Readability}. The main theorem retains provisional
candidate status conditional on H1/H2 and the precise local source facts
stated in the article. The vertex-count corollary has the separate additional
import just described. The accompanying Public Research Assurance Record
maps these claims to evidence and remaining assurance. This protocol is
not external accreditation or certification. Finite identities and exact
sample configurations supplement the continuous arguments; no checker
mechanically verifies their uniformity, compactness or the imported proofs.

\paragraph{AI assistance and actual human assessment.}
OpenAI Codex assisted substantively with proof development, calculation,
checking and exposition. ChatGPT (OpenAI) provided adversarial AI component
review of the precursor proof; its report records the accepted premises,
context exposure, participating AI subtasks and limits on independence.
Claude (Anthropic) provided adversarial AI manuscript review and a separate
exposition assessment; the report records its actual scope and disclosed
conditions. Robert Barritz directed the work, commissioned checks and review, and
retains release and correction responsibility. No qualified human mathematical
examination or formal proof verification is documented. The fresh-context AI exposition assessment and affected revision checks
are recorded in the support; this does not document human understanding.

\paragraph{Tools and computational resources.}
Python and SymPy check specified exact algebraic identities. A separately
written reviewer program uses exact arithmetic in $\mathbb Q(\sqrt2)$ on
positive-parameter configurations. Supplementary numerical searches are
exploratory. These are finite checks, not certified
global optimization or formal verification. Core reproduction uses local
Python packages with the pinned installation files supplied, and needs no
solver, accelerator, network service or external AI. The report gives the
commands, versions, checked scope and material limits.

\paragraph{Supporting material and reproducibility.}
The article and sources are accompanied by
\begin{quote}\footnotesize
\nolinkurl{PLANAR_DECAGON_QUARTER_SUPPORT_V1_20261106.zip}\\
\nolinkurl{report/PLANAR_DECAGON_QUARTER_VERIFICATION_REPORT_V1_20261106.pdf}.
\end{quote}
The support's \texttt{README.md}, \texttt{verify\_support.py} and
\texttt{REPRODUCE.md} distinguish proof inspection, file integrity,
finite replay and source rebuilding. Exact source premises, original
review text, code, expected results and evidence limitations are included.
Checksums identify bytes; they do not establish correctness.

\paragraph{Reuse and corrections.}
Original text, code and data are offered under CC0~1.0 Universal. Included
software and cited materials retain their applicable rights and notices.
Reports may be submitted at \url{https://tally.so/r/XxVr7O}, identifying
the edition and affected statement. Robert Barritz retains correction
responsibility. Released editions will be preserved, with substantive
corrections linked to the versions they affect under the response process
recorded in the support.

\end{document}